\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.16in,textheight=9.00in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools,microtype,xcolor}
\definecolor{ink}{RGB}{25,60,92}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdftitle={A Szpiro Inequality for Abelian Varieties},
 pdfauthor={Zhong-Peng Zhou}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\F}{\mathbf F}
\newcommand{\OO}{\mathcal O}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\length}{\operatorname{length}}
\newcommand{\hF}{h_{\mathrm F}}
\newcommand{\hN}{h_{\mathrm N}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Tlog}{\mathcal T}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Nm}{\mathrm N}
\newcommand{\dd}{\mathrm d}
\newcommand{\Sw}{\operatorname{Sw}}
\newcommand{\av}{\frac{1}{[L:\Q]}}

\title{A Szpiro Inequality for Abelian Varieties}
\author{Zhong-Peng Zhou}
\email{zhouzhongpeng@westlake.edu.cn}
\date{}
\begin{document}
\begin{abstract}
Let $K$ range over number fields of degree $d_K=[K:\Q]\le d$.
For a $g$-dimensional abelian variety $A/K$, write $N_A$ for the
norm of its Artin conductor. For every $\eps>0$ we prove
\[
 \hF(A)\le\hN(A/K)\le
 \left(\tfrac12+\eps\right)\frac{\log N_A}{d_K}
 +\left(\tfrac g2+\eps\right)\frac{\log|\Disc K|}{d_K}
 +O_{g,d,\eps}(1),
\]
where $\hF$ is the stable Faltings height and $\hN$ is the Faltings
height computed over $K$. The coefficient of the conductor term is
independent of $g$. For fixed $K$ the discriminant term can be
absorbed into the constant.
For a semistable curve $C/K$ of genus $g\ge2$ with Jacobian
$J$, the norm of the Deligne discriminant satisfies
$D_C\ll_{g,d,\eps} (|\Disc K|^g N_J)^{4+2/g+\eps}$.
\end{abstract}
\maketitle

\section{Introduction}

For a $g$-dimensional abelian variety, a prime of semistable
reduction with toric rank one occurs once in the conductor. A prime
of totally toric reduction occurs $g$ times. A height bound in terms
of the set of bad primes assigns the same weight to both. Using the
short logarithmic tangent vector theorem of OpenAI
\cite[Theorem 10.2(2)]{OAI}, we obtain leading weights $1/2$
and $g/2$, respectively.

Let $K$ be a number field of degree $d_K$. Write $\Nm v$ for the
cardinality of the residue field at a finite place $v$. For an abelian
variety $A/K$ let $f_v$ denote the Artin conductor exponent, including
the Swan term, of $V_\ell A$ for $\ell$ different from the residue
characteristic at $v$. Put
\[
 F_K(A)=\frac{\log N_A}{d_K}
       =\frac1{d_K}\sum_v f_v\log\Nm v,\qquad
 D_K=\frac{\log|\Disc K|}{d_K}.
\]
All logarithms are natural. We write $\hF(A)$ for the absolute stable
Faltings height and $\hN(A/K)$ for the height computed with the
N\'eron model over $\OO_K$. The normalizations are given in
\S\ref{sec:heights}.

\begin{theorem}\label{thm:main}
Fix $g,d\ge 1$ and $\eps>0$. For every number
field $K$ with $d_K\le d$ and every abelian variety $A/K$ of dimension $g$,
\begin{equation}\label{eq:main}
 \hF(A)\le\hN(A/K)\le
 \left(\frac12+\eps\right)F_K(A)
 +\left(\frac g2+\eps\right)D_K+O_{g,d,\eps}(1).
\end{equation}
For fixed $K$, absorbing the discriminant term into the constant gives
\begin{equation}\label{eq:fixed}
 \hN(A/K)\le\left(\frac12+\eps\right)
      \frac{\log N_A}{[K:\Q]}+O_{g,K,\eps}(1).
\end{equation}
There is no restriction on the polarization or on the reduction of $A$.
\end{theorem}

The assertion for the stable height has a local refinement.
Let $c_v$ be the base change conductor at $v$, measured on
the Lie algebra of the N\'eron model. Thus
\[
 C_K(A):=\hN(A/K)-\hF(A)=\frac1{d_K}\sum_v c_v\log\Nm v.
\]
For $x\in\mathbf R$ write $x_+=\max(x,0)$.

\begin{theorem}\label{thm:weight}
For $A/K$ as in Theorem~\ref{thm:main},
\begin{equation}\label{eq:weight}
 \hF(A)\le\left(\frac12+\eps\right)
 \left(gD_K+\frac1{d_K}\sum_v
      \min\{g,(f_v-2c_v)_+\}\log\Nm v\right)+O_{g,d,\eps}(1).
\end{equation}
\end{theorem}

At a semistable place $c_v=0$ and $f_v$ equals the toric rank $t_v$.
In general the weight in \eqref{eq:weight} is at most both $f_v$ and $g$.
The subtraction of $2c_v$ allows us to pass back to $\hN$
without increasing the coefficient of $F_K$.

\subsection*{Previous work}
Hindry's generalized Szpiro conjecture \cite[Conjecture 3.4]{Hindry}
bounds $\hN(A/K)$ for fixed $K$ by
$(g/2+\eps)\log N_A+O(1)$. The logarithm on the right in that
formulation is unnormalized. Gao and Gu \cite[Conjecture 12.1]{GG}
use the stable height and ask, in the semistable case, for a bound
linear in $\log N_A$ with a coefficient depending on $g$ and $K$.

Write $R_K(A)=d_K^{-1}\sum_{f_v>0}\log\Nm v$. Goel
\cite[Theorems 3.4 and 1.1]{Goel}, using his Premise~(V), obtains
\[
 \hF(A)\le (g/2+\eps)(D_K+R_K(A))+O(1),\qquad
 \hN(A/K)\le (g/2+\eps)(D_K+F_K(A))+O(1).
\]
The stable height bound in terms of $R_K$ also appears in Sernau's
formalization of results of Alp\"oge, Anonymous and Claude
\cite{Sernau}. For elliptic curves both coefficients of
\eqref{eq:main} occur in \cite[Theorem 5]{GoelRel}.
For semistable $A$ our estimate gives each bad prime the leading
coefficient $t_v/2$ in place of $g/2$.

\subsection*{An application to curves}
Let $C/K$ be a smooth projective geometrically connected curve of
genus $g\ge2$ with semistable reduction and Jacobian $J$.
Write $D_C$ for the norm of the Deligne discriminant.
For fixed $K$, the inequality $\log D_C\le12d_K(\hF(J)+O_g(1))$ of
von K\"anel \cite[Proposition 5.1(iv)]{vK} and Theorem~\ref{thm:main}
give $D_C\ll_{g,K,\eps}N_J^{6+\eps}$. Moriwaki's weak positivity
theorem gives a smaller exponent.

\begin{corollary}\label{cor:curve}
For every $\eps>0$, uniformly over number fields $K$ of degree $d_K\le d$,
\[
 D_C\ll_{g,d,\eps} \bigl(|\Disc K|^g N_J\bigr)^{4+2/g+\eps}.
\]
In particular, for fixed $K$ one has $D_C\ll_{g,K,\eps}N_J^{\,4+2/g+\eps}$.
\end{corollary}

Let $R_C$ be the product of the norms of the bad primes of $C$.
The bound in \cite[Theorem 2.1]{GoelTam} has exponent $4g+2+\rho$
on $R_C$ for any $\rho>0$. With the same exponent,
\eqref{eq:common} replaces $R_C$ by $N_J^{1/g}$. If the toric rank
is one at every bad prime, then $N_J=R_C$ and the leading exponent
on $R_C$ drops from $4g+2$ to $4+2/g$. Section~\ref{sec:curves}
gives the local comparison and a weighted bound for separating nodes.

\subsection*{The coefficients}
Masser's examples \cite{Masser} obstruct the endpoint $1/2$ over a
fixed field. Goel \cite[Theorem 5(3) and Appendix D.1]{GoelRel}
gives elliptic curves of bounded conductor over varying fields
with $\hF(E)-D_K/2$ unbounded above. In \S\ref{sec:sharp} we
give semistable examples for both endpoints. In the second family
the fields are real quadratic and all bad primes lie over $2$ and $3$.
Together with Theorem~\ref{thm:main} they show that for $d\ge2$,
\[
 \hN(A/K)\le\alpha F_K(A)+\beta D_K+O_{g,d,\alpha,\beta}(1)
 \qquad(d_K\le d)
\]
holds precisely when $\alpha>1/2$ and $\beta>g/2$, even with $\hF$
in place of $\hN$. Thus the infimum for a common coefficient in
\cite[Open Question 6.2]{Goel} is $g/2$ when quadratic fields are allowed.

\subsection*{Method of proof}
On a smooth compactification of a fine Siegel moduli space let $E$
be the bundle of invariant differentials. For a tangent vector $v$
the Kodaira--Spencer map \eqref{eq:ks} gives a symmetric form
$\theta(v)\colon E\to E^\vee$. If this map is invertible, its
determinant belongs to $(\det E)^{-2}$. This accounts for the factor
$2$ on the height side of the argument. The geometric precedent is
the degree formula of Green, Griffiths and Kerr
\cite[(VI.A.11)]{GGK} for a variation of weight one on a curve.
There the rank of the monodromy logarithm bounds the local
contribution to twice the Hodge degree.

At a retained place over $p$ the short basis vectors, after multiplication
by $p$, reduce modulo $p$ to multiples of a single Euler vector $\xi$.
Thus the poles of all the matrices are controlled by
$M=\theta(\xi)$. Modulo the maximal ideal, $M$ is a linear
combination of residues that factor through the same space of
toric differentials.
Over a ramified base the ring modulo $p$ has nilpotents. We use the
length of $\im M$ over this ring and compute the effect of inertia
on both arguments of the form. The two changes of lattice account
for $2c_v$ in \eqref{eq:weight}.

The short basis theorem leaves a proper closed exceptional set.
On a component of this set every tangent direction may
give a singular form. We filter the two spaces of a Kronecker
representation by slope and apply King's criterion to each quotient.
The row and column degrees of a semi-invariant control its poles by
the length of the corresponding image. These lengths have sum at most
$\length(\im M)$. Semipositivity for the determinants of the successive
Higgs subbundles then gives the required inequality for $\det E$.

The induction on exceptional sets and the passage to arbitrary
polarizations are carried out in \S\ref{sec:proof}.

\medskip
\noindent\textbf{Use of AI.}
The author used generative AI to assist in reviewing the literature,
developing and checking proofs, and drafting and revising the manuscript.

\section{Short logarithmic tangent vectors}\label{sec:input}

The local condition in the short basis theorem is a congruence
modulo the rational prime $p$, including at ramified places.

\subsection{The Euler vector}
Let $(Y,D)$ be a smooth projective geometrically integral variety
over a number field $k$ with a reduced strict normal crossings divisor.
Put $\mathcal B=\Omega^1_Y(\log D)$ and $\Tlog=\mathcal B^\vee$.
Fix a smooth projective model of the pair with relative strict normal
crossings outside a finite set of rational primes, including the
primes ramified in $k$. For a finite extension $F/k$, a point $y\in(Y-D)(F)$ and $w\mid p$ in $F$
over a remaining prime, write $\Tlog_w^0$ for the lattice given by
the section $y$. Assume $e_w=e(w/p)$ is prime to $p$. There is a
canonical element
\[
 \xi_w\in \Tlog_w^0/p\Tlog_w^0 .
\]
After unramified extension choose $\pi^{e_w}=p$. The ring modulo $p$
is $\kappa[\pi]/(\pi^{e_w})$ with $\kappa$ the enlarged residue field.
Let $\partial=(\pi/e_w)\,\dd/\dd\pi$ on this ring. If $z$ is a boundary
parameter with $z(y)=\pi^a u$ and $u$ a unit, the defining rules are
\begin{equation}\label{eq:euler}
 \dd f(\xi_w)=\partial(\overline{f(y)}),\qquad
 (\dd\log z)(\xi_w)=a/e_w+\partial(\bar u)/\bar u .
\end{equation}
The derivation kills unramified constants. Changing $\pi$ by a root
of unity of order dividing $e_w$ leaves both expressions unchanged,
so the vector descends. The logarithmic rule respects products and
$z\,\dd\log z=\dd z$. A morphism of good models taking the open
part into the open part pulls back a boundary equation locally to a
monomial times a unit. Thus it sends the Euler vector to the Euler
vector. The same formulas give compatibility with further tame
extension, since the old uniformizer is a power of the new one up to
an unramified root of unity. Modulo $\pi$ all ordinary differentials
pair to zero and only the terms $a/e_w$ remain.

\subsection{Norms and the short basis}
We use absolute logarithmic heights. For a line bundle $P$, a nonzero
vector $s\in P_y(L)$, and finite norms with $|p|_w=p^{-1}$ for $w\mid p$,
our convention is
\begin{equation}\label{eq:height}
 h_P(y)=-\av\left(\sum_{p}\sum_{w\mid p}[L_w:\Q_p]\log\|s\|_w
             +\sum_{\sigma:L\hookrightarrow\C}\log\|s\|_\sigma\right).
\end{equation}
The first sum ranges over all finite places. Each complex embedding
is counted separately. In a model frame the finite contribution
before division by $[L:\Q]$ is $\ord_w(s)\log\Nm w$, with
$\ord_w(\pi_w)=1$. We use model metrics at almost all primes and
continuous norms at infinity.

Norms on a bundle $U$ can be chosen by taking generators
$s_i$ of $U^\vee\otimes P$ and $a_j$ of $P$ for a sufficiently positive
$P$, and setting $\|v\|=\max_i|s_i(v)|/\max_j|a_j|$ in a common frame.
For $U=\Tlog$ we also choose generators of $\Tlog\otimes P$.
We exclude the finitely many additional primes where the three lists
fail to extend as generating sets.
Fixed bundle maps on a projective variety are bounded in these norms,
with bound one outside a finite set of primes. One can see uniformity
over extensions by taking a finite cover by homogeneous principal
opens, normalizing the maximum coordinate to one, and choosing an open
whose defining polynomial has absolute value bounded below. Such a
bound follows from the homogeneous Nullstellensatz applied to the
cover. Any fixed finite list of regular functions on the chosen open
is then bounded, integrally so at almost all primes.

\begin{theorem}[OpenAI {\cite[Theorem 10.2(2)]{OAI}}]\label{thm:short}
Fix $(Y,D)$ as above, a very ample $H$ with
$h_H\ge1$, an integer $b\ge1$ and $\delta>0$. Enlarge the excluded
set to contain all $p\le b[k:\Q]$. There exist a proper closed subset
$Y_0\subset Y$ and a constant $C$ with the following property.
For $y\in (Y\setminus(D\cup Y_0))(\bar k)$ with $F=k(y)$ and
$[F:k]\le b$, the tangent space $\Tlog_y$ has an $F$-basis
$v_1,\dots,v_{\dim Y}$ such that
\begin{enumerate}
\item $\log\|v_j\|_\sigma\le\delta h_H(y)+C$ for every embedding $\sigma$,
and $\|v_j\|_w\le1$ above the excluded primes,
\item for each remaining $p$ and each $j$ there is
$c_{j,p}\in\F_p$ such that at every $w\mid p$,
\begin{equation}\label{eq:short}
 pv_j\in\Tlog_w^0,\qquad pv_j\bmod p\Tlog_w^0=c_{j,p}\xi_w .
\end{equation}
\end{enumerate}
\end{theorem}

Here $\xi_w$ is the vector denoted by $\theta_w$ in
\cite[Lemma 10.1]{OAI}. To obtain the stated bounds, use the embedding
given by $H$ and a rational error in $(0,\delta)$. The embedding
height differs from $h_H$ by $O(1)$. We do not need effectivity.
In \S\ref{sec:matrices} only the common direction in
\eqref{eq:short} will matter.

\section{The Hodge bundle and the two heights}\label{sec:heights}

\subsection{Base change}
Let $\Acal$ be the N\'eron model of $A/K$ and
$\omega_{\Acal}=(\Lie\Acal)^\vee$. The height $\hN(A/K)$ is the
Arakelov degree of $\det\omega_{\Acal}$ divided by $d_K$, with
\[
 \|\omega\|_\sigma^2=(2\pi)^{-g}\int_{A_\sigma(\C)}
             |\omega\wedge\bar\omega|.
\]
This is the convention of \cite[(3.8)--(3.10)]{Hindry}. Computing
the same height over a field of semistable reduction gives $\hF(A)$.
For a finite extension $L_w/K_v$ of ramification index $e$ over which
$A$ is semistable, let $\Acal'$ denote its N\'eron model over
$\OO_{L_w}$. Set
\begin{equation}\label{eq:c}
 c_v=\frac1e\length_{\OO_{L_w}}
 \operatorname{coker}\bigl(\Lie\Acal\otimes\OO_{L_w}
                            \longrightarrow\Lie\Acal'\bigr).
\end{equation}
A semiabelian model with connected fibres is the identity component
of the N\'eron model, and its formation commutes with further
extension \cite[\S7.4, Proposition 3 and Corollary 4]{BLR}.
Thus $c_v$ is independent of the extension. Dualizing the inclusion
in \eqref{eq:c} puts the new differential lattice \emph{inside} the
old one after scalar extension, with colength $ec_v$. Taking
determinants gives
\begin{equation}\label{eq:jump}
 \hN(A/K)=\hF(A)+C_K(A),\qquad
 C_K(A)=\frac1{d_K}\sum_v c_v\log\Nm v\ge0.
\end{equation}

We shall use a bounded extension giving semistable reduction.
One may always take $K(A[15])$. Indeed, at residue characteristic $p$
choose $\ell\in\{3,5\}$ different from $p$. Inertia over this field
acts trivially modulo $\ell$. By semistable reduction and the inertia
criterion \cite[\S7.4, Theorems 1 and 6]{BLR}, a normal subgroup
of finite index acts trivially on its invariants in $T_\ell A$ and on
the quotient by these invariants. The invariant lattice is saturated.
On both pieces the entire inertia group therefore has finite image
congruent to the identity modulo $\ell$. The principal congruence
subgroup is torsion free for odd $\ell$, since for $a\ge1$ and
$B\not\equiv0\bmod\ell$ the entries of $(1+\ell^a B)^q-1$
have minimum valuation $a+\ord_\ell(q)$ for every prime $q$.
Hence inertia acts unipotently, which gives the assertion.

\subsection{Moduli with level}
For the moment assume that $A$ is principally polarized over $K$.
Take $n=120$, so the principal level subgroup is neat and
$15\mid n$. Over a number field containing $\mu_n$
take the fine moduli space $M$ of principally polarized abelian
varieties with full symplectic level $n$ and a fixed Weil pairing.
We work on a geometric component, enlarging the ground field if
necessary. There is a smooth projective toroidal compactification
$X$ with strict normal crossings boundary $\Delta$, a semiabelian
extension $G/X$ of the universal family, and a logarithmic
Kodaira--Spencer map
\begin{equation}\label{eq:ks}
 E=(\Lie G)^\vee,\qquad \lambda=\det E,\qquad
 \theta:E\longrightarrow E^\vee\otimes\Omega_X^1(\log\Delta).
\end{equation}
Here the identification of the second Hodge bundle with $E^\vee$
uses the principal polarization. We use the Siegel case of
\cite[Theorem 1.41(1), (3)--(4), (6)--(7) and Proposition 6.9]{Lan},
with Condition~1.29 as corrected in item~(7) of the author's errata.
By \cite[Proposition 2.8(2)]{LanFans} we may choose a smooth projective
cone decomposition invariant under changes of symplectic marking.
Indeed $\mathrm{GSp}_{2g}(\widehat{\Z})$ normalizes the principal
level subgroup, and the symplectic changes of marking permute the
cusp labels and their cones. The changes of marking therefore extend
to $X$ by \cite[Theorem 1.41(6)]{Lan}.

The induced identifications of $E$ extend as well. At any
codimension-one point this follows from the description by the
N\'eron identity component, and normality extends the isomorphisms
and their inverses over $X$. The group law and equivariance of
$\theta$ hold by density. In particular we retain the action of
$-1$ on $E$ even though it acts trivially on the base. All these
data, together with the semiabelian family and the identities on the
open part, spread out away from a fixed finite set of primes.

We will use two properties of $\lambda$. First, its pullback to any
projective birational model of a subvariety of $X$ meeting $M$ is
big. Indeed, a positive power of $\lambda$ comes from an ample line
bundle on the minimal compactification, and the contraction is an
isomorphism over $M$ \cite[Ch.~V]{FC}. Second, we need an upper
bound for the stable height in terms of a Weil height for $\lambda$.
We include the comparison since its direction is important here.

\begin{lemma}\label{lem:compare}
For a fixed Weil height of $\lambda$ and all $x\in M(L)$,
\[
 \hF(G_x)\le \hN(G_x/L)\le h_\lambda(x)+O(1),
\]
uniformly in $x$ and $L$.
\end{lemma}
\begin{proof}
At infinity take a nonvanishing local frame of $\lambda$ and extend it
by translation to an invariant top form. In relative analytic coordinates
about the identity, its coefficient is bounded away from zero on
a sufficiently small product of polydiscs. Integrating over the fibre
polydisc alone bounds the Faltings norm below. Compactness of $X(\C)$
gives a uniform lower bound relative to any fixed continuous metric.

For the finite places take finitely many principal opens of $X$ and
smooth charts of $G$ about the identity. With parameters $t$ and
auxiliary variables $s$, we may put the identity at the origin and
write the equations and the open condition in the form
\[
 F(t,s)=s+\text{terms of degree at least two},\qquad q(t,s)\ne0,
 \qquad q(0,0)=1 .
\]
Indeed, invert the auxiliary Jacobian block at the section, eliminate
the linear terms in $t$ by a linear change of $s$, and normalize the
open condition by its value there. The $t$-vectors give a frame of
$\Lie G$. By the norm comparison in \S\ref{sec:input}, we can choose a
chart at each $w\mid p$ with all coefficients bounded in terms of $p$
and integral for almost all $p$. The same comparison applies to the
frame and its dual.

Choose an integer $a_p\ge0$, zero for almost all $p$, so that
$p^{-a_p}F(p^{a_p}t,p^{a_p}s)$ and $q(p^{a_p}t,p^{a_p}s)$ are integral.
Inverting the new open condition and the auxiliary Jacobian determinant
gives a smooth $\OO_{L_w}$-scheme containing the origin. Its generic
map to $G_x$ extends to the N\'eron model $\mathcal N$. Differentiation
at the origin gives, for the lattice $T_0$ of the original frame,
\[
 p^{a_p}T_0\subset\Lie\mathcal N,\qquad
 \omega_{\mathcal N}\subset p^{-a_p}T_0^\vee .
\]
Thus on the determinant the N\'eron norm is at least
$|p|_w^{ga_p}$ times the coordinate norm. All losses in the
normalized sum \eqref{eq:height} are bounded independently of $L$.
This proves the upper bound, and \eqref{eq:jump} gives the other one.
\end{proof}

\section{The local conductor estimate}\label{sec:local}

Choose a finite Galois extension $k/\Q$ over which the data of
\S\ref{sec:heights} are defined, with $\mu_n\subset k$. For $d_K\le d$
put $L=Kk(A[n])$. Choose a symplectic marking of $A_L$ and let
$x\in M(L)$ be the corresponding point. We exclude a fixed finite set
of rational primes containing the exceptional primes of the models,
the primes ramified in $k$, the primes dividing $n$, and all primes
at most
\[
 d[k:\Q]\,|\GL_{2g}(\Z/n\Z)|\ge [L:\Q].
\]
The primes ramified in $K$ can vary. For a remaining prime $p$ and
$w\mid v\mid p$ in $L/K/\Q$, write
\[
 e=e(w/v),\qquad m=e(v/p),\qquad R=\OO_{L_w}/p .
\]
Let $E_w$ be the Hodge lattice at the section $x$ and put
\[
 M_w=\theta_x(\xi_w):E_w\otimes R\longrightarrow E_w^\vee\otimes R,
 \qquad \ell_w=\length_R(\im M_w).
\]

\begin{proposition}\label{prop:local}
Let $t$ and $u$ be the toric and unipotent ranks of the connected
special fibre of the N\'eron model over $\OO_{K_v}$. Then
\begin{equation}\label{eq:local}
 \ell_w+2ec_v\le e(t+2u)+ge(m-1)\le ef_v+ge(m-1).
\end{equation}
In particular, when $p$ is unramified in $K$ and $A$ is semistable
at $v$, one has $\ell_w\le et$.
\end{proposition}

The length in this statement is taken modulo $p$, even if $p$ is
not a uniformizer. For example, multiplication by $\pi$ on
$\kappa[\pi]/(\pi^e)$ has rank zero on the residue field and image
of length $e-1$. We first identify the subspace on which the
residues can be nonzero.

\subsection{Residues at a crossing}

\begin{lemma}\label{lem:res}
At a geometric point $x_0$ of $\Delta$, let
$1\to T\to G_0\to B\to 0$ be the semiabelian fibre of $G$.
The residues of $\theta$ along \emph{all} branches through $x_0$,
viewed as bilinear forms, factor in both variables through the same
quotient
\begin{equation}\label{eq:torus}
 E_{x_0}=\omega_{G_0}\longrightarrow\omega_T .
\end{equation}
This holds also on the geometric special fibres of the model after
excluding a fixed finite set of rational primes.
\end{lemma}

\begin{proof}
Work first on a small complex polydisc about $x_0$ with boundary
$z_1\cdots z_r=0$. Put $t'=\dim T$ and let $V$ be the rational first
homology of a nearby abelian fibre with its alternating polarization
form $Q$. We describe a system of periods that extends across the
whole polydisc.

A basis of the period lattice of $G_0$ extends locally to holomorphic
periods. Indeed, the relative exponential is defined near zero by
invariant vector fields. Subdivision followed by multiplication
extends it near any given period. Its fibre derivative there is
invertible, so the assertion follows by the implicit function theorem.
The loops $s\mapsto\exp(sv(z))$, $0\le s\le1$, of the extended periods
give single-valued homology classes off the boundary. An integral
relation at one point persists on the connected open part and hence
at the centre, so these classes are independent. They span a space
$W\subset V$ of dimension $2g-t'$ fixed pointwise by all the local
monodromies. It contains $L_T=H_1(T,\Q)$ of dimension $t'$, by the
homotopy sequence for $G_0\to B$.

We claim that $W^\perp=L_T$. On the algebraic family $G|_M$,
the pullback of the Poincar\'e bundle by the graph of the
polarization represents twice the polarization. Taking the
closure of a representing divisor extends this line bundle to
the regular total space $G$. Restrict the extension to the
polydisc. The real two-tori given by pairs of extended periods
vary continuously up to the centre, so their Chern numbers can be
computed on $G_0$. Every algebraic line bundle on $G_0$ comes
from $B$. Indeed the split torus torsor is a fibre product of
punctured line bundles on $B$. Compactify each to a projective
line bundle. Restriction on Picard groups is surjective by
regularity, and the extra generators in the projective bundle
formula can be taken to be boundary classes. Hence a pair
involving a torus period has zero pairing. Dimension gives the
claim. Since $U_j$ is symplectic and fixes $W$ pointwise,
\[
 (U_j-1)V\subset L_T\subset W,\qquad
 (U_i-1)(U_j-1)=0 .
\]

Choose a rational Lagrangian in $W$ containing $L_T$ whose periods
at the centre form a complex basis of $\Lie G_0$. To justify the
choice, put $b=\dim B$. The complexification of $W/L_T$ maps onto
$\Lie B$ with kernel $P$ of dimension $b$. For $b>0$ the Lagrangians
meeting $P$ nontrivially form a locus of dimension at most
\[
 (b-1)+b(b-1)/2<b(b+1)/2,
\]
by first choosing a line in $P$ and then a Lagrangian in its
symplectic quotient. Rational points are dense in the Lagrangian
Grassmannian by its open cell of symmetric matrices. Lift a transverse
rational Lagrangian to $W$. For $b=0$ take $L_T$ itself.

Take a basis $a_1,\dots,a_g$ of this Lagrangian starting with a basis
of $L_T$, and complete it to a rational symplectic basis. Normalizing
the invariant differentials by the $a$-periods gives a holomorphic
frame through the centre. In flat coordinates the periods off the
boundary have the form $(I,Z)$ with $Z$ symmetric and $\Im Z>0$.
Continuation about $z_j=0$ adds a rational symmetric matrix $C_j$ to
$Z$. By the monodromy computation, $C_j$ is supported on
the leading $t'\times t'$ block. We have
\begin{equation}\label{eq:period}
 Z=\sum_{j=1}^r C_j\frac{\log z_j}{2\pi i}+Z_0
\end{equation}
with $Z_0$ holomorphic on the polydisc. Indeed, for each coordinate
vector $q$ and each sum of two such vectors choose $a>0$ integral
clearing the denominators of $q^t C_jq$. The function
$\exp(2\pi i a q^tZq)$ is bounded and single-valued. It extends
holomorphically and is a monomial times a unit since it has no zero
off the boundary. Its winding numbers are $a q^t C_jq$. Taking a
logarithm of the unit and polarizing proves \eqref{eq:period}.

Removing the logarithmic translations gives the canonical extension,
since the connection then has logarithmic poles with nilpotent
residues. The Hodge frame becomes $(I,Z_0)$ and still spans a
subbundle, identifying the extended Hodge bundle with $\omega_G$.
Pairing $(0,\dd Z)$ with $(I,Z)$ gives $\dd Z$ up to a fixed nonzero
scalar determined by the normalization of the polarization pairing.
By \eqref{eq:period} the residue along $z_j=0$ is proportional to
$C_j$. Only the leading $t'\times t'$ block can be nonzero. Since
the first $t'$ periods determine the restriction to $T$, all residues
factor through \eqref{eq:torus} in both variables.

Stratify the boundary first by its branches. At each generic point
spread out the torus, the abelian quotient and the smooth quotient
map with its kernel over a dense open, after a finite \'etale cover
splitting the torus. Continue by Noetherian induction on the complement.
On each reduced stratum the vanishing
of each residue on $\ker(E\to\omega_T)$ in either variable is an
algebraic bundle identity, proved above on complex points. The finite
stratification, covers, exact sequences and identities spread out after
inverting finitely many primes. This proves the last assertion.
\end{proof}

\subsection{The two lattices}
We record a trace argument, also used in \cite[Proposition 4.1]{Goel}.
After unramified extension we may work with a totally ramified Galois
extension of local fields $P'/P$ of degree $e$ with group $I$.
Write $\Lambda,\Lambda'$ for the respective N\'eron Lie lattices,
identified on the generic fibre after extension. Then
\begin{equation}\label{eq:trace}
 \sum_{\tau\in I}\tau z\in\Lambda\quad(z\in\Lambda').
\end{equation}
Indeed, take the Weil restriction of an affine neighbourhood of the
identity section in the upper N\'eron model. It is smooth over
$\OO_P$ by the infinitesimal lifting criterion. The sum of conjugate
points on the generic fibre maps it generically to $A$. This map
extends by the N\'eron property. Its differential at the identity is
the displayed trace. In the tame case division by $e$ gives
$\Lambda=(\Lambda')^I$.

For later use, even in the wild case, a basis $s_i$ of $\OO_{P'}$
over $\OO_P$ and its trace-dual basis $s_i^*$ give
\[
 z=\sum_i s_i^*\sum_{\tau\in I}\tau(s_i z).
\]
Hence $\mathfrak D_{P'/P}\Lambda'\subseteq\OO_{P'}\Lambda$, where
$\mathfrak D$ is the different. If $A$ is semistable over $P'$ then
\[
 c_v\le\frac ge\ord_{P'}(\mathfrak D_{P'/P})
       \le\frac ge\bigl(e-1+\ord_{P'}(e)\bigr).
\]
The second bound follows by differentiating the Eisenstein polynomial
of a uniformizer. The nonzero terms of its derivative at that
uniformizer have distinct valuations modulo $e$. Apply this after
the unramified part of $K_v(A[15])/K_v$. The degree is bounded in
terms of $g$ and $\ord_{P'}(e)/e\le d\,\ord_p(e)$. In particular
\begin{equation}\label{eq:bad}
 c_v=O_{g,d,p}(1)\qquad(v\mid p).
\end{equation}

\subsection{Inertia on the Euler form}
Return to $w\mid v\mid p$ as in Proposition~\ref{prop:local}. Unramified
extension does not change the lengths in question. We work over a
strictly henselian base, with residue field $\kappa$, and choose
$\pi^{em}=p$. Then
\[
 R=\kappa[\pi]/(\pi^{em}),\qquad \tau\pi=\zeta\pi,
\]
where $\tau$ generates the relative inertia group $I$ of order $e$
and $\zeta$ is a primitive $e$-th root of unity. Indeed $\pi^e$ can be
chosen in the lower field by tame ramification.

We verify that the symmetric form on $E_w\otimes R$ satisfies
\begin{equation}\label{eq:equiv}
 M_w(\tau a,\tau b)=\tau M_w(a,b).
\end{equation}
Write $\gamma_\tau$ for the change of marking determined by
$\tau\alpha=\alpha\gamma_\tau$ for the chosen marking $\alpha$.
Inertia fixes the local image of $k$ and the Weil pairing.
The marking distinguishes $\gamma_\tau$ from $-\gamma_\tau$,
which induce the same action on the moduli space. The marked
object has no automorphisms. Thus applying $\tau$ and changing the
marking back gives the descent action of $A/K_v$ on the generic
fibre. Properness extends $x$ to the valuation ring, and separatedness
preserves the change-of-marking relation. The pulled-back semiabelian
scheme is the N\'eron identity component. Hence $E_w$ is the actual
N\'eron Hodge lattice and its semilinear action is the one just
described. The derivation in \eqref{eq:euler} commutes with $\tau$,
and the extra root of unity in the unit factor contributes zero.
Equivariance of $\theta$ now proves \eqref{eq:equiv} over the whole
ring $R$.

\begin{proof}[Proof of Proposition~\ref{prop:local}]
Take a basis $b_1,\ldots,b_g$ of the Hodge lattice with
$\tau b_i=\zeta^{-a_i}b_i$, $0\le a_i<e$. Lift a residue eigenbasis
and apply $e^{-1}\sum_{j=0}^{e-1}\zeta^{ja_i}\tau^j$ to the respective
lifts. Let $T$ be the torus in the upper semiabelian special fibre.
The tame multiplicity formula
\cite[Lemma 3.2, Definition 3.3 and Proposition 3.6]{HN} gives
\begin{equation}\label{eq:mult}
 \#\{i:a_i\ne0\}=u,\qquad \dim_\kappa(\omega_T)^I=t.
\end{equation}
Only dimensions of invariant spaces enter here, so passing to duals
or reversing the action does not affect these identities. For the
signs of the weights, the Lie basis dual to $b_i$ has characters
$\zeta^{a_i}$. Its invariant lattice has basis obtained by multiplying
each dual vector by $\pi^{d_i}$, with $d_i=0$ if $a_i=0$ and
$d_i=e-a_i$ otherwise. By \eqref{eq:trace} and \eqref{eq:c},
\begin{equation}\label{eq:sumjump}
 ec_v=\sum_i d_i=eu-\sum_i a_i .
\end{equation}

Let $D=\operatorname{diag}(\pi^{a_i})$ and write $M=M_w$ in this basis.
The vectors $\pi^{a_i}b_i$ are invariant. Thus \eqref{eq:equiv} gives
\[
 DMD\in\operatorname{Mat}_g(R^I),\qquad
 R^I=\kappa[\pi^e]/(\pi^{em}).
\]
In $DMD\bmod\pi$ only the block $a_i=a_j=0$ can survive. On that block
we have the restriction of the reduced Euler form to the invariant
space. By \eqref{eq:euler} it is a linear combination of the residues
at the reduction of $x$, or zero in the interior. The quotient
\eqref{eq:torus} is $I$-equivariant since the torus is characteristic.
Lemma~\ref{lem:res} and \eqref{eq:mult} show that the rank is at most $t$.

The crucial point is that the same constant matrix represents $DMD$
modulo $\pi^e$. By a constant column operation all but at most $t$
columns can be put in $\pi^e R^g$. Each of these generates a cyclic
module of length at most $em-e$, and any column generates one of
length at most $em$. Consequently
\[
 \length_R\im(DMD)\le t em+(g-t)(em-e)=et+ge(m-1).
\]
Right multiplication by $D$ loses at most $\length_R\operatorname{coker}D$
in image length, and left multiplication loses at most
$\length_R\ker D$. Both lengths equal $\sum_i a_i$. By
\eqref{eq:sumjump},
\[
 \ell_w\le et+ge(m-1)+2\sum_i a_i
          =e(t+2u-2c_v)+ge(m-1).
\]

Finally $f_v=t+2u+\Sw_v$. Indeed, inertia invariants in the rational
Tate module have dimension $2(g-t-u)+t$. Over the strict henselization
prime-to-$p$ torsion on the special fibre lifts uniquely by
\'etaleness, and invariant torsion extends by the N\'eron property.
Passing to Tate modules removes the finite component group, and the
unipotent radical contributes nothing. This proves \eqref{eq:local}.
\end{proof}

In particular $2c_v\le 2u\le f_v$ at every retained place. Combining
\eqref{eq:local} with the trivial bound $\ell_w\le gem$ gives
\begin{equation}\label{eq:clip}
 \ell_w\le ge(m-1)+e\min\{g,(f_v-2c_v)_+\}.
\end{equation}

\section{Several Kodaira--Spencer matrices}\label{sec:matrices}

Let $Z$ be a positive-dimensional geometrically integral closed
subvariety of $X$ meeting $M$. Take a smooth projective birational
model $Y\to Z$ with a strict normal crossings divisor $D$ containing
the inverse image of $\Delta$. Write $E,\lambda$ also for their
pullbacks. The logarithmic differential gives the Higgs field
\[
 \theta:E\longrightarrow E^\vee\otimes\Omega^1_Y(\log D).
\]
On a curve, symmetry gives a generically invertible map
$Q\to Q^\vee\otimes\Omega^1_Y(\log D)$ for $Q=E/\ker\theta$.
At $x\in D$ its determinant vanishes to order at least
$\rk Q-\rk(\operatorname{Res}_x\theta)$, as in \cite[(VI.A.11)]{GGK}.
In higher dimension every tangent direction may give a singular
form even after dividing out the common kernel. We therefore use
all directions together.

We allow further modifications of $Y$ before applying
Theorem~\ref{thm:short}. Choose a number field $k$ over which
the final model and auxiliary data are defined. Fix the norms of
\S\ref{sec:input} and enlarge the finite set of excluded primes
so that all bundles, maps and exact sequences below extend over
the remaining primes. Let $L/k$ be a finite extension such that
$L/\Q$ is tamely ramified at every retained prime. For
$y\in(Y-D)(L)$ put
\[
 M_w=\theta_y(\xi_w),\qquad
 \ell_w=\length_{\OO_{L_w}/p}(\im M_w),\qquad
 \mathcal L(y)=\av\sum_w\ell_w\log\Nm w ,
\]
where $w$ ranges over the places of $L$ above the retained primes.
For fixed $y$, at all but finitely many such $w$ we have $e(w/p)=1$
and $y$ reduces outside $D$. Then the derivation in \eqref{eq:euler}
vanishes and ordinary differentials generate the logarithmic cotangent
lattice. Thus $\xi_w=0$ at these places and the sum is finite.

\begin{proposition}\label{prop:global}
One can choose $Y$ and a dense open $Y^\circ\subset Y-D$ such that
for every very ample $H$ on $Y$ and all $\delta,\eta>0$,
\begin{equation}\label{eq:global}
 2h_\lambda(y)\le\mathcal L(y)+(g\delta+2\eta)h_H(y)+O(1)
\end{equation}
whenever $L$ is as above and $y\in Y^\circ(L)$ admits an $L$-basis
$v_1,\ldots,v_s$ of $\Tlog_y$, $s=\dim Y$, satisfying the bounds
and congruences of Theorem~\ref{thm:short} with parameter $\delta$.
We allow fixed norm bounds at the excluded primes.
For fixed norms, excluded primes and constants in the bounds,
the implied constant is independent of $L$, $y$ and the basis.
\end{proposition}

\subsection{A filtration of the source and the target}
At the geometric generic point put $U=E_{\bar\eta}$,
$V=E^\vee_{\bar\eta}$, and let $W\subset\operatorname{Hom}(U,V)$
be the image of the tangent space under $\theta$. A basis of the
tangent space gives a representation of the Kronecker quiver with
$s$ arrows. A subrepresentation is a pair $(S,T)$ with $WS\subset T$,
where $WS$ denotes the span of the images. Use the slope
\[
 \mu(S,T)=\frac{\dim S}{\dim S+\dim T}
\]
for nonzero pairs. Semistability means that the slope of each
subrepresentation is at most that of the whole representation.

There is a unique largest subrepresentation of maximal slope.
Indeed, the sum of two subrepresentations of maximal slope again has
maximal slope, by additivity of the two dimensions and the upper
bound on the slope of the intersection. Take this subrepresentation
and repeat in the quotient. The slopes decrease strictly, since a
subobject of the quotient of equal or larger slope would contradict
the choice at the preceding step on taking its inverse image. This
gives the Harder--Narasimhan filtration with semistable quotients.
It is independent of the arrow basis and descends to the generic
point by uniqueness.

Take the closure of the graph of the resulting rational section of
the product of the two flag bundles and resolve it, including the
boundary. This gives flags of subbundles $U_{\le i}\subset E$ and
$V_{\le i}\subset E^\vee$, $1\le i\le l$, on the new $Y$, with
locally free quotients. The Higgs field preserves the flags since its
composites from $U_{\le i}$ to the corresponding target quotients
vanish generically. The pullback is still the Higgs bundle of the
canonical extension. Indeed the connection has commuting nilpotent
residues at a crossing, and the new residues are sums of these with
nonnegative integral coefficients. The Hodge subbundle pulls back
as a subbundle and agrees with the extended filtration by density.

Denote the successive quotients by $U_i,V_i$, of ranks $a_i,b_i$,
and their Higgs maps by $\theta_i$. Let $W_i$ be the generic
arrow space acting on the $i$th quotient. If $a_i b_i>0$,
semistability applied to $(S,W_i S)$ reads
\begin{equation}\label{eq:semistable}
 a_i\dim(W_i S)\ge b_i\dim S\qquad(S\subset U_{i,\bar\eta}).
\end{equation}
We allow $a_i=0$ or $b_i=0$.

\subsection{A polynomial for a rectangular block}
Fix one block with $a=a_i>0$, $b=b_i>0$. Write $A_1,\ldots,A_s$
for the $b$-by-$a$ matrices of its arrows in chosen bases.
By King's criterion \cite[Definitions 1.1, 2.1 and Proposition 3.1]{King},
there is an integer $q>0$ and a polynomial $P$ nonzero on the generic
tuple such that
\begin{equation}\label{eq:weightP}
 P((B A_j G^{-1})_j)=\det(B)^{qa}\det(G)^{-qb} P((A_j)_j),
 \qquad G\in\GL_a,\quad B\in\GL_b .
\end{equation}
Indeed the character has weights $(-b,a)$, zero on the dimension
vector and nonnegative on each subrepresentation by
\eqref{eq:semistable}. Diagonal matrices in \eqref{eq:weightP} show
that every monomial has degree $qb$ in each column and $qa$ in each
row, summed over the arrows. Its total degree is $qab$.

For fixed $q$ the space of these polynomials is defined over $\Q$.
After clearing denominators the coefficients in \eqref{eq:weightP}
satisfy rational linear equations. Fix a basis with integral coefficients.
The space is preserved by any invertible linear recombination of the
arrows. Consequently the locus where some basis polynomial is nonzero
is open, dense, and independent of the tangent basis used to test it.
Intersect these opens for all blocks. At a point $y$ in the resulting
open, use $A_j=\theta_i(v_j)$ and choose one basis polynomial nonzero
on this tuple. By \eqref{eq:weightP} its value, used at every
place of $L$, is a single nonzero vector in the fibre of
\[
 (\det V_i)^{qa}\otimes(\det U_i)^{-qb}.
\]

Let $M_{i,w}$ be the induced map on the block modulo $p$, and
$\ell_{i,w}$ its image length. We claim, in integral frames, that
\begin{equation}\label{eq:smith}
 -\ord_w P((A_j)_j)\le q\min(a,b)\ell_{i,w}.
\end{equation}
Over $\OO_{L_w}/p$ put $M_{i,w}$ in Smith normal form, and lift the
two changes of basis to integral invertible matrices. They do not
change the valuation in \eqref{eq:smith}. By \eqref{eq:short} every
$pA_j$ is a multiple of this same diagonal matrix modulo $p$.
Here it suffices that the multipliers lie in $\OO_{L_w}/p$,
even if they depend on $w$.
If the nonzero diagonal entries are $\pi^{d_1},\ldots,\pi^{d_r}$, with
$0\le d_k<e_w=\ord_w(p)$, then all $A_j$ are integral away from
these positions. At position $(k,k)$ their pole orders are at most
$e_w-d_k$. Each monomial uses that position at most $q\min(a,b)$
times by the row and column degrees. Summing and using
$\ell_{i,w}=\sum_k(e_w-d_k)$ proves the claim.

\subsection{Heights and semipositivity}
Write
\[
 u_i=h_{\det U_i}(y),\qquad z_i=h_{\det V_i}(y),\qquad
 \mathcal L_i=\av\sum_w\ell_{i,w}\log\Nm w.
\]
The logarithm of the archimedean norm of the chosen polynomial
value is at most $qa_i b_i\delta h_H(y)+O(1)$. This follows from the
boundedness of $\theta_i$ on the compact model and finiteness of the
list of polynomials. At the excluded finite places the norms are
bounded above, so their contribution to the height is bounded below.
Computing the height of the line by \eqref{eq:height} and using
\eqref{eq:smith} gives
\begin{equation}\label{eq:oneblock}
 b_i u_i-a_i z_i
 \le\min(a_i,b_i)\mathcal L_i+a_i b_i\delta h_H(y)+O(1).
\end{equation}
For a block supported at one vertex the same inequality holds
trivially. The flag sequences on the retained models are locally
split since their quotients are locally free. They remain exact
modulo $p$, even at ramified places. We have
\begin{equation}\label{eq:subadd}
 \sum_i\ell_{i,w}\le\ell_w .
\end{equation}
Indeed, projection onto the last target quotient maps $\im M_w$
onto $\im M_{l,w}$. Its kernel contains the image of the preceding
filtered part, so induction gives \eqref{eq:subadd}.
No invariance of the flags under inertia is required.

For $P_j=U_{\le j}\oplus V_{\le j}$, put $r_j=\rk P_j$. This is a
Higgs subbundle of $E\oplus E^\vee$ on which all Higgs operators
have trace zero, since they map the first summand into the second
and kill the second. Hence the line subbundle $\det P_j$ lies in the
kernel of the Higgs field on $\bigwedge^{r_j}(E\oplus E^\vee)$.
This exterior power is the graded bundle of the corresponding
exterior power of the polarized variation. Formation of the
canonical extension commutes with exterior powers here by unipotence
of the local monodromy. Brunebarbe's semipositivity theorem
\cite[Theorem 1.8]{Brun} gives that $(\det P_j)^\vee$ is nef.
Since adding any positive rational multiple of an ample class makes
a nef class ample, for each $\eta>0$ we have
\begin{equation}\label{eq:partial}
 S_j:=\sum_{i\le j}(u_i+z_i)\le\eta h_H(y)+O_\eta(1),
 \qquad S_l=O(1).
\end{equation}
The last relation uses $\det E\otimes\det E^\vee\simeq\OO_Y$.

\begin{proof}[Proof of Proposition~\ref{prop:global}]
Set $\beta_i=(b_i-a_i)/(a_i+b_i)=1-2\mu_i$. These numbers increase
and lie in $[-1,1]$. Multiply \eqref{eq:oneblock} by $2/(a_i+b_i)$
and sum. The sum on the left is
\begin{align*}
 \sum_i\bigl(u_i-z_i+\beta_i(u_i+z_i)\bigr)
 &=2h_\lambda+\beta_l S_l
   -\sum_{j<l}(\beta_{j+1}-\beta_j)S_j+O(1)\\
 &\ge 2h_\lambda-2\eta h_H-O_\eta(1)
\end{align*}
by \eqref{eq:partial}. As $2a_i b_i/(a_i+b_i)\le(a_i+b_i)/2$,
the result is
\begin{equation}\label{eq:strongglobal}
 2h_\lambda\le
 \sum_i\frac{2\min(a_i,b_i)}{a_i+b_i}\mathcal L_i
 +(g\delta+2\eta)h_H+O(1).
\end{equation}
Now use \eqref{eq:subadd}.
\end{proof}

\begin{remark}
For example, consider the space of symmetric matrices
\[
 \begin{pmatrix}0&0&x\\0&0&y\\x&y&0\end{pmatrix}.
\]
Every member is singular, although there is no common kernel. The
first two source coordinates and the last target coordinate give a
subrepresentation of dimensions $(2,1)$. It and the quotient of
dimensions $(1,2)$ satisfy \eqref{eq:semistable}, with slopes $2/3$
and $1/3$. They therefore give the filtration above. Both coefficients
of $\mathcal L_i$ in \eqref{eq:strongglobal} are $2/3$. This example
concerns the linear algebra alone.
\end{remark}

\section{Proof of the height inequalities}\label{sec:proof}

We first prove Theorem~\ref{thm:weight} for principally polarized
abelian varieties. Write
\[
 W_K(A)=\frac1{d_K}\sum_v \min\{g,(f_v-2c_v)_+\}\log\Nm v .
\]

\subsection{The estimate on a dense open set}
Fix $g,d$ and an error $\eps_0>0$. Let $Z$ be as in
\S\ref{sec:matrices} and choose the final model $Y$, the flags and
the polynomials of that section. Fix a very ample line bundle $H$
on $Y$ and add a constant to its height so that $h_H\ge1$.
Enlarge the finite Galois extension $k/\Q$ so that all these data
are defined over $k$. The pullback of $\lambda$ is big, so there is an
integer $c>0$ for which $\lambda^c\otimes H^{-1}$ has a nonzero
section. Away from its zero divisor,
\[
 h_H(y)\le c h_\lambda(y)+O(1).
\]
Choose positive rational numbers $\eta,\delta$ so small that
\begin{equation}\label{eq:epsilon}
 2-c(g\delta+2\eta)>0,\qquad
 \frac1{2-c(g\delta+2\eta)}\le\frac12+\eps_0 .
\end{equation}
Put $b=d|\GL_{2g}(\Z/n\Z)|$. Spread out $f:Y\to X$, the flags
with their locally free quotients and the Higgs maps. We may require
$f(Y-D)\subset X-\Delta$ on every retained fibre. Indeed, the image
of $f^{-1}(\Delta)\setminus D$ in the arithmetic base is constructible
and misses the generic point, hence is finite. Fix all exclusions,
including those of \S\S\ref{sec:input}--\ref{sec:matrices}, before
applying Theorem~\ref{thm:short} with $b$ and $\delta$.

Consider a marked point $x$ of $Z\cap M$ arising from $A/K$, with
marking over $L=Kk(A[n])$. On the isomorphism locus it lifts uniquely
to $y\in Y(L)$. Since $[L:k]\le b$, we have $[k(y):k]\le b$ and
$[L:\Q]\le b[k:\Q]$. In particular all retained primes are tame
in $L$. Restrict to the dense open where Theorem~\ref{thm:short},
Proposition~\ref{prop:global} and the height comparison above apply.
A short basis over $k(y)$ remains a basis over $L$.
At the retained primes the congruences persist by \eqref{eq:euler}.
By functoriality the image of the Euler vector under
$Y\to X$ is exactly the vector at $x$. Consequently the matrix in
Proposition~\ref{prop:global} is the one in Proposition~\ref{prop:local},
even when $Z$ itself is not preserved by changes of marking.

For each retained $v\mid p$ sum \eqref{eq:clip} over $w\mid v$.
The relations
\[
 \sum_{w\mid v}e(w/v)\log\Nm w=[L:K]\log\Nm v,\qquad
 \sum_{p}\sum_{v\mid p}(e(v/p)-1)\log\Nm v\le\log|\Disc K|
\]
give
\begin{equation}\label{eq:sum}
 \mathcal L(y)\le W_K(A)+gD_K .
\end{equation}
The inequality uses the lower bound for the exponent of the
different, and the omitted weights in $W_K$ are nonnegative.
By \eqref{eq:global} we have
$(2-c(g\delta+2\eta))h_\lambda(y)\le\mathcal L(y)+O(1)$.
Lemma~\ref{lem:compare}, \eqref{eq:epsilon} and \eqref{eq:sum} give
\[
 \hF(A)\le h_\lambda(y)+O(1)
 \le\left(\tfrac12+\eps_0\right)\mathcal L(y)+O(1)
 \le\left(\tfrac12+\eps_0\right)(W_K(A)+gD_K)+O(1).
\]

\subsection{The exceptional sets}
Start with the geometric components of $X$. Since $Y\to Z$ is
projective and birational, the complement of the chosen open has
proper closed image in $Z$. Adjoin the complement of the isomorphism
locus and repeat on each geometric irreducible component of the
resulting closed set meeting $M$, choosing new data on its own model.
The dimension drops at every step, and
in dimension zero Lemma~\ref{lem:compare} bounds the stable height.
Taking the maximum of the finitely many constants proves
\eqref{eq:weight} for principally polarized abelian varieties.

\subsection{Removing the polarization}
We use the local equality $c_v(A)=c_v(A^\vee)$. To see it, choose
any polarization $\phi:A\to A^\vee$ over $K$. Raynaud's local
isogeny formula \cite[Theorem 2.1.1]{Raynaud} says that the two
Lie indices of an isogeny and its dual add up to $\ord_v(\deg\phi)$.
Since $\phi$ is self-dual, its index is $\ord_v(\deg\phi)/2$.
After extension of ramification index $e$ the new index is $e$ times
the old one. Taking determinants in the commutative square for
$\Lie\phi$ and the two base change maps of \eqref{eq:c} now gives
the equality. Also $\hN(A/K)=\hN(A^\vee/K)$ by
\cite[Corollary 2.1.3]{Raynaud}, and the stable heights agree by
base change.

By Zarhin's trick \cite[Theorem 1.1(ii) and Remark 1.4]{Zarhin},
$B=(A\times A^\vee)^4$ admits a principal polarization over $K$.
Both heights are additive under products, and a polarization identifies
the rational Tate modules of $A$ and $A^\vee$. Hence
\[
 \dim B=8g,\qquad \hF(B)=8\hF(A),\qquad
 f_v(B)=8f_v(A),\qquad c_v(B)=8c_v(A).
\]
The cap in $W_K(B)$ is $8g$, so $W_K(B)=8W_K(A)$. Applying the
principally polarized estimate in dimension $8g$ and dividing by
eight proves Theorem~\ref{thm:weight}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
At all sufficiently large rational primes, uniformly in $A$ and $K$,
$2c_v\le f_v$ by \eqref{eq:sumjump} and the conductor formula, using
$B$ if necessary. For the remaining primes use \eqref{eq:bad} and
$\sum_{v\mid p}\log\Nm v\le d_K\log p$. Thus
\[
 W_K(A)+2C_K(A)\le F_K(A)+O_{g,d}(1).
\]
Apply Theorem~\ref{thm:weight} with $\eps_0=\eps/g$ and add $C_K(A)$
using \eqref{eq:jump}. The right hand side is at most
\[
 \left(\tfrac12+\eps_0\right)(F_K(A)+gD_K)
       -2\eps_0 C_K(A)+O_{g,d,\eps}(1).
\]
Dropping the nonpositive term proves \eqref{eq:main}, and fixing $K$
gives \eqref{eq:fixed}.
\end{proof}

\section{Discriminants of curves}\label{sec:curves}

Let $C/K$ be a smooth projective geometrically connected curve of
genus $g\ge2$ and put $J=\operatorname{Jac}(C)$. Choose a finite
extension $L/K$ over which $C$ has a stable model. At a finite place
$w$ of $L$ we may check the local comparisons below after strict
henselization. This faithfully flat extension preserves the uniformizer
and gives an algebraically closed residue field. Formation of
N\'eron models commutes with this base change
\cite[\S7.2, Corollary 2]{BLR}.

A geometric node with local equation $xy=u\pi_w^m$, $u$ a unit,
has thickness $m$. Its type is zero if partial
normalization at that node leaves the fibre connected. Otherwise
its type is the smaller of the arithmetic genera of the two pieces.
For $0\le i\le\lfloor g/2\rfloor$ put
\[
 d_i(C)=\av\sum_w\delta_{i,w}\log\Nm w,\qquad
 a_0=g,\qquad a_i=4i(g-i)\quad(i>0),
\]
where $\delta_{i,w}$ is the sum of the thicknesses of nodes of type
$i$. Further base change multiplies each thickness by the ramification
index, so $d_i(C)$ is independent of $L$.

\begin{proposition}\label{prop:nodes}
For every $\eta>0$,
\begin{equation}\label{eq:nodes}
 \sum_i a_i d_i(C)\le(8g+4+\eta)\hF(J)+O_{g,\eta}(1).
\end{equation}
The constant is independent of the field of definition of $C$.
\end{proposition}
\begin{proof}
On the stack $\overline{\mathcal M}_g$ of stable curves let
$\Lambda=\det\pi_*\omega_\pi$ for the universal curve $\pi$, and
let $\Delta_i$ denote the reduced boundary of type $i$. Write
$\lambda=c_1(\Lambda)$ and $\Delta=\sum_i\Delta_i$.
In characteristic zero the class
\[
 (8g+4)\lambda-\sum_i a_i\Delta_i
\]
is weakly positive over $\mathcal M_g$ by Moriwaki
\cite[Theorem B]{Moriwaki}. We use the classes pulled back from
the coarse space with Moriwaki's normalization. In particular the
class there for type one is half the coarse boundary class.
These identifications hold in the rational Picard group.
Moriwaki \cite[\S3]{Moriwaki} defines the classes by pullback
to the tricanonical Hilbert scheme. Its map to the stack is a
$\mathrm{PGL}$-torsor, so pullback on Picard groups is injective.
Indeed a trivialization upstairs descends since its descent ratio
is an invertible function on each group fibre, hence constant
and equal to one at the identity.

Take a rational $t$ with $0<12t<\eta$. The class
$t(12\lambda-\Delta)$ comes from an ample rational class by
Cornalba and Harris \cite[Theorem 1.3]{CH}. Adding it to the
preceding class and clearing denominators gives a line bundle
\[
 \Lambda^{\otimes A}\Bigl(-\sum_i B_i\Delta_i\Bigr),\qquad
 A=n(8g+4+12t),\quad B_i=n(a_i+t),
\]
with finitely many global sections having no common zero on
$\mathcal M_g$. Indeed, this is the generation assertion in
\cite[Theorem B]{Moriwaki} pulled back to the stack, with $n$
sufficiently divisible. We may use sections over $\Q$, since
global sections commute with extension of the ground field.

Keep the boundary twist while extending the sections over $\Z$.
The stack is smooth and proper over $\Z$, with normal crossings
boundary \cite[Theorems 1.6 and 5.2]{DM}. The same line bundle
therefore exists over $\Z$ using the closures of the boundary
divisors. Multiplying the sections by a common nonzero integer
makes them regular on this integral model. This can be checked by
clearing denominators on finitely many affine \'etale charts
covering the stack. The descent identities persist by flatness.

View the resulting sections as sections of $\Lambda^{\otimes A}$
and choose one, $s$, nonzero at $C$. Pull it back along the stable
model over $\OO_L$. At every finite place,
\[
 \ord_w(s)\ge\sum_i B_i\delta_{i,w}.
\]
Indeed each local branch of the boundary is cut out by the
smoothing parameter of a node, whose valuation is its thickness
\cite[(2.4)]{deJong}. The lattice on $\Lambda$ is the determinant
of the invariant differentials of the N\'eron model of $J_L$.
Indeed, on resolving a node the contraction of the inserted
rational chain induces an isomorphism on $H^1(\mathcal O)$ of
the geometric special fibres by the normalization sequence.
Both relative $H^1$ modules are free and commute with base change,
so Nakayama's lemma gives the isomorphism over the valuation ring.
Now use relative duality and the identification
of the connected Picard scheme of the regular model with the
N\'eron identity component \cite[Proposition 2.3 and Theorem 2.5]{DM}.

At infinity the Faltings norm on $\Lambda$ is $\pi^{-g/2}$
times the determinant norm induced by the pairing
$(\alpha,\beta)\mapsto\frac{i}{2}\int_C\alpha\wedge\bar\beta$.
For a basis with normalized period matrix $(I,\Omega)$ the
latter norm of its determinant is $(\det\Im\Omega)^{1/2}$, by
\cite[(3.1), (6.2) and the paragraph after (6.4)]{deJong}.
The factor follows by integration over the period parallelepiped
in the convention of \S\ref{sec:heights}. In a complex chart
near a stable curve with smoothing parameters $z_1,\ldots,z_r$,
a member of a local frame of $\pi_*\omega_\pi$ has the form
$f\,\dd x/x$ near $xy=z_j$, with $f$ bounded on a smaller chart.
Integration over $|z_j|/c<|x|<c$ bounds its squared norm there by
$O(1+|\log|z_j||)$. The integral away from the nodes is bounded.
Hadamard's inequality thus bounds the norm of a determinant frame
by a fixed power of $1+\sum_j|\log|z_j||$. The coefficient of $s$
is divisible by $\prod_j z_j^{B_{i(j)}}$, where $i(j)$ is the type
of the node. These zeros absorb the logarithmic growth. Compactness
of $\overline{\mathcal M}_g(\C)$ gives a common upper bound for
the norms of the finitely many sections.

Taking the normalized Arakelov degree and dividing by $n$ gives
\[
 \sum_i(a_i+t)d_i(C)\le(8g+4+12t)\hF(J)+O_{g,t}(1).
\]
This inequality itself bounds $\hF(J)$ from below for fixed $g,t$.
Dropping the extra terms on the left and increasing $12t$ to $\eta$
proves \eqref{eq:nodes}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:curve}]
Fix $\rho>0$ and $d_K\le d$. Choose $\eta,\delta>0$ so that
$(8g+4+\eta)(1/2+\delta)\le4g+2+\rho$.
Apply Theorem~\ref{thm:weight} with error $\delta$ to
\eqref{eq:nodes}. For arbitrary reduction over $K$ this gives
\begin{equation}\label{eq:weightedcurve}
 \sum_i a_i d_i(C)\le
 (4g+2+\rho)\bigl(W_K(J)+gD_K\bigr)+O_{g,d,\rho}(1).
\end{equation}

Now assume semistability over $K$. Resolving a node of thickness
$m$ gives $m$ geometric nodes on the minimal regular model
\cite[proof of Lemma 1.12 and Proposition 2.3]{DM}. Thus
$\log D_C=d_K\sum_i d_i(C)$ by \cite[\S2]{vK}. Also
$W_K(J)=F_K(J)=d_K^{-1}\log N_J$. Since $a_i\ge g$, multiplying
\eqref{eq:weightedcurve} by $d_K/g$ gives
\begin{equation}\label{eq:common}
 \log D_C\le (4g+2+\rho)
 \left(\log|\Disc K|+\frac{\log N_J}{g}\right)+O_{g,d,\rho}(1).
\end{equation}
Taking $\rho=g\eps$ gives
\[
 \log D_C\le (4+2/g+\eps)\log\bigl(|\Disc K|^g N_J\bigr)+O_{g,d,\eps}(1).
\]
Exponentiating proves the uniform bound. For fixed $K$ the factor
involving $|\Disc K|$ is constant.
\end{proof}

\subsection*{Comparison with the bad primes of the curve}
For semistable $C$, write $S_C$ for its bad primes, so that
$R_C=\prod_{v\in S_C}\Nm v$. The arithmetic Bogomolov--Miyaoka--Yau
inequality of Alp\"oge and an anonymous collaborator, as quoted in
\cite[(6) and Theorem 2.1]{GoelTam}, gives \eqref{eq:common} with
$\log R_C$ in place of $g^{-1}\log N_J$ and an effective constant.
Our argument does not give an effective constant.

Let $\Gamma_v$ be the geometric dual graph at $v$ and $g_X$ the genus
of the normalization of a component $X$. The normalization sequences
for units and for the structure sheaf give $t_v=b_1(\Gamma_v)$ and
$g-t_v=\sum_X g_X$, respectively. Since $f_v(J)=t_v$,
\begin{equation}\label{eq:rad}
 \log R_C-\frac{\log N_J}{g}
 =\sum_{v\in S_C}\left(1-\frac{t_v}{g}\right)\log\Nm v\ge0.
\end{equation}
Equality holds precisely when all components of all geometric bad
fibres are rational. A fibre of compact type, such as two elliptic
curves joined at a node, has $t_v=0$. Such a bad prime divides
$D_C$ and is absent from $N_J$. The explicit weighted bound in
\cite{Sernau} uses a different invariant $\tau_v$.

For fixed $K$, since $4+2/g\le5$, the exponent $6$ itself suffices
on $N_J$ for every $g\ge2$. This proves the semistable case of
Conjecture~(D) in \cite[\S2]{vK}, whose conductor also counts
primes where $C$ has bad reduction and $J$ has good reduction.
The minimal equation discriminant in Conjecture~$(\Delta)$ there
is a different invariant.

\section{The two endpoints}\label{sec:sharp}

Masser \cite{Masser} obtains stronger examples for the elliptic
discriminant. Here we treat the two coefficients of the height bound
in Theorem~\ref{thm:main}. These examples do not address optimality
in Corollary~\ref{cor:curve}.

\begin{proposition}\label{prop:fixedsharp}
Fix $K$, $g\ge1$ and $C\ge0$. Among principally polarized semistable
abelian varieties of dimension $g$ over $K$ one has
\[
 \sup_A\left(\hF(A)-\tfrac12F_K(A)-C\log(2+F_K(A))\right)=+\infty .
\]
\end{proposition}
\begin{proof}
Let $q_1,\dots,q_r$ be the first $r$ odd primes. For a large positive integer $m$
put $k=\lfloor r\log_2 m\rfloor$. Among the $(m+1)^r$ integers
$\prod_i q_i^{2e_i}$, $0\le e_i\le m$, two are congruent modulo
$2^k$. Divide by their greatest common divisor and call the results $a<c$.
They are coprime odd squares supported on the $q_i$. Put $b=c-a$.
Then $2^k\mid b$ and $\log c\le 2m\sum_i\log q_i$.

For $E:y^2=x(x+a)(x-b)$ over $\Q$ the substitution
$x=4X$, $y=8Y+4X$ gives
\[
 Y^2+XY=X^3+\frac{a-b-1}{4}X^2-\frac{ab}{16}X,\qquad
 \Delta=\frac{(abc)^2}{256},\qquad c_4=a^2+ab+b^2 .
\]
For $k\ge5$ this is integral and $c_4$ is a unit at every prime
dividing $abc$. These primes give multiplicative reduction and
all others give good reduction. The same dichotomy holds after
base change to $K$. In particular,
\[
 F_K(E)\le\log\operatorname{rad}(abc)
       \le\log c-k\log2+O_r(1).
\]
Since $c_4$ and $\Delta$
are coprime and $3c^2/4\le c_4\le c^2$, we have
$h(j_E)=6\log c+O(1)$. The estimate
\[
 \hF(E)\ge\tfrac1{12}h(j_E)-\tfrac12\log(1+h(j_E))-O(1)
\]
follows, for instance, from \cite[(50)]{Pazuki} over a semistable
field. Taking the product polarization on $E^g$ gives
\[
 \hF(E^g)-\tfrac12 F_K(E^g)
 \ge \tfrac{g(r-1)}2\log m-O_{g,r}(1).
\]
As $\log(2+F_K(E^g))\le\log m+O_{g,r}(1)$, choose $r>1+2C/g$
and let $m$ tend to infinity.
\end{proof}

For any $1\le t\le g$, take $E^t$ times the $(g-t)$th power of a
fixed semistable elliptic curve. Outside a fixed finite set all bad
places then have toric rank $t$. Thus the weight $t/2$ in a sum over
semistable places cannot be decreased at any one rank while the
weights at the other ranks remain fixed.

\begin{proposition}\label{prop:quadsharp}
There are real quadratic fields $K$ and semistable elliptic curves
$E/K$ with
\[
 F_K(E)=\tfrac12\log2+\log3,\qquad
 \hF(E)-\tfrac12 D_K\longrightarrow+\infty .
\]
\end{proposition}

\begin{proof}
We specialize the quadratic Legendre family in
\cite[Appendix D.1]{GoelRel} and choose a twist with multiplicative
reduction at every place over $2$ and $3$.
Given $k\ge1$, set $N=4\cdot5^{k-1}$. Choose positive multiples
$n,m$ of $N$ such that
\[
 a=2^n,\quad b=3^m,\qquad 2<a/b<3.
\]
Indeed, for $\theta=\log2/\log3$ take a sufficiently large $j$ with
$\{j\theta\}\in(\theta/N,1/N)$, then set
$n=Nj$ and $m=N\lfloor j\theta\rfloor$. Put
\[
 s=\sqrt{a^2-b^2},\qquad K=\Q(s),\qquad w=a+s.
\]
Since $s^2\equiv-1\bmod8$, the field is real quadratic and $2$
ramifies. Also $w(a-s)=b^2$. We have $a\equiv b\equiv1\bmod 5^k$,
so $s/5^{\lfloor k/2\rfloor}$ is an algebraic integer. The
discriminant of the order it generates gives
\begin{equation}\label{eq:disc}
 D_K\le\log a-\lfloor k/2\rfloor\log5+\log2 .
\end{equation}

Consider
\[
 E:\quad y^2=x(x+w^2)(x-b^2)=x^3+2swx^2-b^2w^2x.
\]
After scaling by $b$ the Legendre parameter is $-w^2/b^2$.
Thus $u=1+w^2/b^2$ satisfies $u^2=4(a/b)^2(u-1)$, the quadratic
relation in the cited construction. Replacing the Legendre coordinate
$X$ by $1-X$ exhibits the twist by $-1$ of the curve with parameter
$u$. Direct calculation gives
\[
 \Delta=64 b^4 w^6 a^2,\quad c_4=16 w^2(4a^2-b^2),\quad
 j=64\,\frac{(4a^2-b^2)^3}{b^4a^2}.
\]
The discriminant is a unit away from $2$ and $3$.

At the place over $2$ make the change $x=4X-sw$, $y=8Y+4X$.
The resulting equation is
\[
 Y^2+XY=X^3+\frac{-sw-1}4X^2-\frac{a^2w^2}{16}X
                     +\frac{a^2sw^3}{64}.
\]
It is integral since $-sw-1=b^2-1-a^2-as$ is divisible by $4$
and $n\ge4$. The new $c_4$ is $w^2(4a^2-b^2)$, a unit, and the
new discriminant has valuation $(2n-6)e(v/2)>0$.

At $3$ the two simple roots of $s^2\equiv a^2\bmod3$ give two
places. Since $w+(a-s)=2a$ is a unit, the valuations of $w$ are
$0$ and $2m$. At the first place the displayed model has $c_4$
a unit and discriminant valuation $4m$. At the second use $x=b^2X$,
$y=b^3Y$. Now $w/b^2$ is a unit, so the equation is integral,
$c_4/b^4$ is a unit and $\Delta/b^{12}$ has valuation $4m$.
All three local equations are minimal and multiplicative. Thus the
conductor has the stated value and
\[
 \frac12\log\Nm_{K/\Q}\Delta_{\min}
    =(2n-6)\log2+4m\log3=6\log a+O(1).
\]

To keep the error bounded we use the archimedean term directly.
For any nonzero invariant differential $\omega$ the product formula
applied to its discriminant gives
\[
 12\hN(E/K)=\frac{\log\Nm_{K/\Q}\Delta_{\min}}{d_K}
 -\frac1{d_K}\sum_{\sigma:K\hookrightarrow\C}
 \log\bigl(|\sigma\Delta(E,\omega)|\,\|\omega\|_\sigma^{12}\bigr).
\]
Indeed the finite discriminant valuations differ from the minimal
ones by $-12\ord_v(\omega)$ in minimal differential frames.
The quantity inside the logarithm is invariant under rescaling
$\omega$ and is a continuous positive function of the complex
$j$-invariant. Here $j=64(4(a/b)^2-1)^3/(a/b)^2$ stays in a fixed
compact set at both embeddings. Thus $\hF(E)=\hN(E/K)=
\tfrac12\log a+O(1)$. Subtracting half of \eqref{eq:disc} gives a
lower bound $\tfrac12\lfloor k/2\rfloor\log5-O(1)$, as required.
Since all bad primes lie above $2$ and $3$, Shafarevich finiteness
forces infinitely many distinct fields $K$.
\end{proof}

Proposition~\ref{prop:fixedsharp} forces $\alpha>1/2$ in the
two-coefficient bound of the introduction. Applying the bound to
$E^g$ in Proposition~\ref{prop:quadsharp} forces $\beta>g/2$ for
$d\ge2$. Conversely, Theorem~\ref{thm:main} gives the bound for
every such pair by taking $\eps$ sufficiently small.

\bibliographystyle{plain}

\bibliography{szpiro-abelian-varieties}

@book{BLR,
 author = {Siegfried Bosch and Werner L{\"u}tkebohmert and Michel Raynaud},
 title = {N{\'e}ron Models},
 series = {Ergebnisse der Mathematik und ihrer Grenzgebiete (3)},
 volume = {21}, publisher = {Springer-Verlag}, address = {Berlin}, year = {1990}
}

@article{Brun,
 author = {Yohan Brunebarbe},
 title = {Symmetric differentials and variations of {Hodge} structures},
 journal = {J. Reine Angew. Math.}, volume = {743}, year = {2018}, pages = {133--161}
}

@book{FC,
 author = {Gerd Faltings and Ching-Li Chai},
 title = {Degeneration of Abelian Varieties},
 series = {Ergebnisse der Mathematik und ihrer Grenzgebiete (3)},
 volume = {22}, publisher = {Springer-Verlag}, address = {Berlin}, year = {1990}
}

@misc{GG,
 author = {Ziyang Gao and Kaiyuan Gu},
 title = {Uniformity in rational torsion and small points on abelian varieties},
 year = {2026}, howpublished = {Preprint, \href{https://arxiv.org/abs/2608.22285v2}{arXiv:2608.22285v2}}
}

@misc{Goel,
 author = {Dave Goel},
 title = {Hindry's (2007) generalized {Szpiro} conjecture holds in all dimensions},
 year = {2026}, howpublished = {Preprint, \href{https://hexagonmath.org/2612.01591}{Hexagon 2612.01591}, \href{https://mathpreprints.org/JECUG.IFQER/v3.pdf}{MathPreprints JECUG.IFQER, v3}}
}

@misc{GoelRel,
 author = {Goel, Dave},
 title = {Relative height laws halve {Szpiro}'s generic discriminant slope and unlock asymptotic {Fermat}},
 year = {2026}, howpublished = {Preprint, \href{https://hexagonmath.org/pdf/2612.02922v2}{Hexagon 2612.02922v2}}
}

@article{HN,
 author = {Lars Halvard Halle and Johannes Nicaise},
 title = {Jumps and monodromy of abelian varieties},
 journal = {Doc. Math.}, volume = {16}, year = {2011}, pages = {937--968}
}

@incollection{Hindry,
 author = {Marc Hindry},
 title = {Why is it difficult to compute the {Mordell--Weil} group?},
 booktitle = {Diophantine Geometry}, series = {CRM Series}, volume = {4},
 publisher = {Edizioni della Normale}, address = {Pisa},
 year = {2007}, pages = {197--219}
}

@article{King,
 author = {Alastair D. King},
 title = {Moduli of representations of finite dimensional algebras},
 journal = {Quart. J. Math. Oxford Ser. (2)},
 volume = {45}, year = {1994}, pages = {515--530}
}

@article{Lan,
 author = {Kai-Wen Lan},
 title = {Toroidal compactifications of {PEL}-type {Kuga} families},
 journal = {Algebra Number Theory}, volume = {6}, year = {2012}, pages = {885--966},
 note = {\href{https://www.kwlan.org/articles/cpt-fam.pdf}{Author's revised version} and \href{https://www.kwlan.org/articles/cpt-fam-err.pdf}{errata}}
}

@article{LanFans,
 author = {Lan, Kai-Wen},
 title = {Integral models of toroidal compactifications with projective cone decompositions},
 journal = {Int. Math. Res. Not. IMRN}, volume = {2017}, number = {11},
 year = {2017}, pages = {3237--3280}
}

@article{Masser,
 author = {David W. Masser},
 title = {Note on a conjecture of {Szpiro}},
 journal = {Ast{\'e}risque}, volume = {183}, year = {1990}, pages = {19--23}
}

@misc{OAI,
 author = {{OpenAI}},
 title = {Vojta's conjecture and strong {Bombieri--Lang}},
 howpublished = {\href{https://github.com/openai/math/blob/2c4c41bc28c6b9ea621a8ca587988cfff55c269c/preprints/Vojtas-conjecture-and-strong-Bombieri-Lang-December-11-2026/paper.pdf}{OpenAI Math Release preprint, December 11 edition}},
 year = {2026}
}

@article{Pazuki,
 author = {Fabien Pazuki},
 title = {Modular invariants and isogenies},
 journal = {Int. J. Number Theory}, volume = {15}, year = {2019}, pages = {569--584}
}

@article{Raynaud,
 author = {Michel Raynaud},
 title = {Hauteurs et isog{\'e}nies},
 journal = {Ast{\'e}risque}, volume = {127}, year = {1985}, pages = {199--234}
}

@misc{Sernau,
 author = {Andrew V. Sutherland},
 title = {Verification files for shorter {Lean} proofs of {Alp{\"o}ge--Anonymous--Claude} results by {Sernau}},
 howpublished = {\href{https://math.mit.edu/~drew/abc-lean/}{Verification archive, December 20, 2026}},
 note = {Statements \texttt{height\_conjecture} and \texttt{szpiro\_higher\_\allowbreak genus\_explicit}}
}

@incollection{Zarhin,
 author = {Yuri G. Zarhin},
 title = {Abelian varieties, quaternion trick and endomorphisms},
 booktitle = {Birational Geometry, K{\"a}hler--Einstein Metrics and Degenerations},
 publisher = {Springer}, address = {Cham}, year = {2023}, pages = {857--864},
 note = {\href{https://arxiv.org/abs/2010.07995}{arXiv:2010.07995}}
}

@article{GGK,
 author = {Mark Green and Phillip Griffiths and Matt Kerr},
 title = {Some enumerative global properties of variations of {Hodge} structures},
 journal = {Mosc. Math. J.}, volume = {9}, year = {2009}, pages = {469--530}
}

@article{CH,
 author = {Maurizio Cornalba and Joe Harris},
 title = {Divisor classes associated to families of stable varieties, with applications to the moduli space of curves},
 journal = {Ann. Sci. {\'E}cole Norm. Sup. (4)}, volume = {21}, year = {1988}, pages = {455--475}
}

@article{DM,
 author = {Pierre Deligne and David Mumford},
 title = {The irreducibility of the space of curves of given genus},
 journal = {Inst. Hautes {\'E}tudes Sci. Publ. Math.}, volume = {36}, year = {1969}, pages = {75--109}
}

@article{deJong,
 author = {Robin de Jong},
 title = {On the height of {Gross--Schoen} cycles in genus three},
 journal = {Res. Number Theory}, volume = {4}, year = {2018}, pages = {Paper No.~38}
}

@misc{GoelTam,
 author = {Goel, Dave},
 title = {Effective subpolynomial {Tamagawa} product bounds for higher-genus {Jacobians}},
 year = {2026}, howpublished = {Preprint, \href{https://hexagonmath.org/pdf/2612.01126v1}{Hexagon 2612.01126v1}}
}

@article{Moriwaki,
 author = {Atsushi Moriwaki},
 title = {Relative {Bogomolov}'s inequality and the cone of positive divisors on the moduli space of stable curves},
 journal = {J. Amer. Math. Soc.}, volume = {11}, year = {1998}, pages = {569--600}
}

@article{vK,
 author = {Rafael von K{\"a}nel},
 title = {On {Szpiro}'s discriminant conjecture},
 journal = {Int. Math. Res. Not. IMRN}, volume = {2014}, number = {16}, year = {2014}, pages = {4457--4491},
 note = {Numbering as in \href{https://arxiv.org/abs/1310.7980}{arXiv:1310.7980}}
}

\end{document}